\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp large deviations for the size of simultaneous core partitions},
 pdfauthor={Yiheng Fang}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Aev}{\mathcal A}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\sgn}{sgn}
\title{Sharp large deviations for the size of\\ simultaneous core partitions}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $X$ be the size of a uniform $(s,t)$-core partition, with $s,t$
coprime, and let $M$ be the maximum size. For $N=s+t$ and $p=s/N$
we prove
$\mathbb P(X\ge xM)=(C(p,x)+o(1))\exp\{-NI_p(x)\}$
uniformly on compact subsets of $(0,1)^2$ in $(p,x)$. We express
the rate and the positive leading constant through the action and
period of a one-dimensional oscillator. In the binary word
representation, the entropy minimizers form a single orbit of
translates. Integration over the orbit cancels the inverse square
root factor from the tail constraint. A joint local limit and a
spectral gap control the quadratic fluctuation weight, and the
period derivative determines the determinant with the translation
mode removed. When $(p,x)$ converges to an interior point, the
fluctuations about the optimally translated profile and the rescaled
excess size, conditional on the tail event, have independent Gaussian
and exponential limits.
\end{abstract}


\section{Introduction}

A partition is an $(s,t)$-core if none of its hook lengths equals $s$
or $t$. For coprime positive integers $s,t$, Anderson \cite{Anderson}
enumerated these partitions, and Olsson and Stanton \cite{OlssonStanton}
determined their maximum size. Write
\[
 N=s+t,\qquad p=s/N,\qquad q=t/N,\qquad
 M_{s,t}=\frac{(s^2-1)(t^2-1)}{24}.
\]
There are $\binom{N}{s}/N$ such partitions. Let $X_{s,t}$ be the number
of boxes in one chosen uniformly, and abbreviate $X=X_{s,t}$ and
$M=M_{s,t}$.

Even-Zohar \cite{EvenZohar} related the size to Watson's two-sample
statistic by means of binary words and proved that $2X/(stN)$ converges
in distribution to Watson's $U^2$ law as both parameters tend to infinity.
For $p$ bounded away from zero and one, the typical size is thus
of order $N^3$, whereas $M$ is of order $N^4$. At the threshold
$X=xM$ the argument of the limiting distribution would be
\[
 \frac{2xM}{stN}=\frac{xpq}{12}N+O(N^{-1}).
\]
The weak limit leaves open the probability of reaching such a
threshold. We determine this probability up to a relative error
tending to zero. For related large deviations of integral statistics
and their two-sample analogues, see Nikitin \cite{Nikitin}.

In the word representation the centered cumulative count of ones
must make an excursion of order $N$ to reach this threshold. Its
entropy cost depends on the entire profile. The two quantities that
determine the answer are the action and period integrals associated
with the logarithmic moment generating function of a centered bit.

For $E>0$ write
\begin{align}
 V(u)&=V_p(u)=\log(q+pe^u)-pu, \nonumber\\
 A(E)&=\int_{V(u)<E}\sqrt{E-V(u)}\,du,\qquad
 B(E)=\int_{V(u)<E}\frac{du}{\sqrt{E-V(u)}} .
 \label{eq:integrals}
\end{align}
We suppress $p$ in functions of the energy $E$ and hold it fixed in
energy derivatives. Put
\[
 R(E)=\frac{A(E)}{B(E)^3},\qquad R_x=\frac{xp^2q^2}{12}.
\]

\begin{theorem}\label{thm:main}
For every $0<p<1$, the function $R$ maps $(0,\infty)$ onto
$(0,p^2q^2/12)$ with $R'(E)>0$ everywhere. For $0<x<1$ let $E=E(p,x)$
be the unique solution of $R(E)=R_x$. Set
\begin{equation}\label{eq:answer}
 I_p(x)=\frac{3A(E)}{B(E)}-E,\qquad
 C(p,x)=\frac{\sqrt{pq}}{\pi\sqrt{R'(E)}} .
\end{equation}
As $N\to\infty$ through coprime pairs $s,t$,
\begin{equation}\label{eq:tail}
 \PP(X_{s,t}\ge xM_{s,t})
   =\bigl(C(p,x)+o(1)\bigr)\exp\{-NI_p(x)\}
\end{equation}
uniformly for $(p,x)$ in any compact subset of $(0,1)^2$.
The rate is strictly increasing and strictly convex in $x$, with
\begin{equation}\label{eq:slope}
 I_p'(x)=\frac{p^2q^2}{12}B(E)^2 .
\end{equation}
\end{theorem}

There is no power of $N$ in the leading factor of \eqref{eq:tail}.
To see why, consider the centered primitive of the binary word,
normalized to have slopes $-p$ and $q$. Its squared $L^2$ norm
determines the size. At a fixed norm the entropy minimizers are all
the translates of one periodic function $h$. A cyclic shift of the
word translates its primitive, and the mesh of shifts is much finer
than the fluctuation scale $N^{-1/2}$. Integrating over the phase with
a window of this width supplies a Jacobian of order $\sqrt N$.
The exact number of ones and the radial constraint together cost a
factor $N^{-1}$ under the tilted product law. Conditioning on the
number of ones restores a factor of order $\sqrt N$.

The constant requires more than this count of powers. The curvature
of the sphere contributes a positive quadratic exponential in the
fluctuations. In the direction $h'$ it cancels the entire Gaussian
density. We integrate that coordinate using the phase window and
prove a uniform exponential bound on the other coordinates. Two
derivatives of the oscillator then enter the calculation. Varying
the energy at fixed multiplier gives the determinant with the
translation mode removed. Varying the multiplier at fixed period
gives the variance in the radial direction. In their product the
period derivative cancels, leaving $R'(E)$.

We derive the exact path statistic in Section~\ref{sec:encoding}.
Sections~\ref{sec:orbit} and~\ref{sec:spectrum} identify the optimizing
orbit and show that translation accounts for the full kernel of the
second variation. The same calculation gives strict positivity of $R'$.
Section~\ref{sec:phase} reduces the tail probability to an integral
over the phase. Section~\ref{sec:local} proves the requisite local
limit and Section~\ref{sec:weight} controls its quadratic weight.
Section~\ref{sec:det} evaluates the constant by comparing the periodic
resolvent with the return map of the oscillator.
In Section~\ref{sec:consequences}, Corollary~\ref{cor:fluctuations}
gives the joint conditional limit of the phase, the profile
fluctuations and the excess size.

\section{The word and its centered primitive}\label{sec:encoding}

Use Lebesgue measure of mass one on $\T=\R/\Z$, represented by $[0,1)$.
Let $\HH$ be the mean-zero subspace of real $L^2[0,1]$, with inner
product $\ip{\cdot}{\cdot}$ and norm $\norm{\cdot}$. For a function $v$
on the interval, its centered primitive is
\begin{equation}\label{eq:K}
 Kv(y)=\int_0^1 k_z(y)v(z)\,dz,\qquad
 k_z(y)=\ind_{\{z<y\}}-(1-z).
\end{equation}
It has derivative $v$ and has equal endpoint values if $\int v=0$.
Unspecified path integrals are over $[0,1]$.

\begin{proposition}\label{prop:word}
Let $\xi$ be a uniform word of $s$ ones and $t$ zeros, identified with
the step function of value $\xi_i$ on $J_i=[i/N,(i+1)/N)$,
$0\le i<N$. The cyclic classes of these words are in bijection with
the $(s,t)$-cores. In this coupling $H=K(\xi-p)$ satisfies
\begin{equation}\label{eq:size}
 X=\frac{N^4}{2}\norm{H}^2+\frac{N^2pq}{12}-\frac{N^2-1}{24}.
\end{equation}
\end{proposition}

\begin{proof}
For a partition $\nu$ with rows padded by zeros, let
$b_i=\nu_i-i$ and $D=\{b_i:i\ge1\}$. Relative to the negative
integers, this set has finitely many additions and equally many
deletions. Conversely, if a set
has this property, its decreasing enumeration $b_1>b_2>\cdots$ has
$b_i=-i$ eventually, so $b_i+i$ gives the rows of a partition.
Summing these rows shows that the size is the sum of the additions
minus the sum of the deletions.

The gaps in $D$ are $j-1-\nu'_j$ for $j\ge1$, where $\nu'_j$ is the
length of column $j$. Indeed, $\nu_{i+1}<j\le\nu_i$ gives precisely the
integers strictly between $b_{i+1}$ and $b_i$, and $j>\nu_1$ fills the
integers above $b_1$. The positive differences of $b_i$ and these gaps
are the hook lengths in row $i$, since
\[
 b_i-(j-1-\nu'_j)=(\nu_i-j)+(\nu'_j-i)+1
\]
is positive exactly for $j\le\nu_i$. Thus the core condition is equivalent to
closure of the gaps under addition of $s$ and of $t$, and implies
closure under addition of $N$.

Index residues in cyclic order by $\rho_i=is\bmod N$, represented in
$[0,N)$. They are distinct by coprimality. Let $c_i$ be the least gap
in class $\rho_i$. In that class the signed number of additions is
$(c_i-\rho_i)/N$, so $\sum_i(c_i-\rho_i)=0$. Summing the corresponding
arithmetic progressions gives
\begin{align*}
 X&=\sum_i\left(\frac{c_i^2-\rho_i^2}{2N}
                       -\frac{c_i-\rho_i}{2}\right)\\
  &=\frac{1}{2N}\sum_i\left(c_i-\frac{N-1}{2}\right)^2
                  -\frac{N^2-1}{24}.
\end{align*}
Gap closure in the two directions around the cycle reads
$-t\le c_{i+1}-c_i\le s$. The congruence of the difference to $s$
forces $c_{i+1}-c_i=s-N\xi_i$ for a bit $\xi_i$. Summation forces
$\sum_i\xi_i=s$.

Conversely, integrate these differences from zero around a word and
shift all vertices to have mean $(N-1)/2$. The shift is integral since
the vertices represent all residues once. Exactly one vertex is now
zero modulo $N$. Starting there gives thresholds in the prescribed
classes, and the progressions of gaps they define have both closure
properties and the required balance. This construction depends only on
the cyclic class. Each class contains $N$ words since any repetition
count divides both $s$ and $N$. Uniform words therefore induce the
uniform measure on cores.

Up to rotation the vertices of $H$ are $((N-1)/2-c_i)/N^2$.
On a segment with endpoint values $v,w$, the mean square of the linear
interpolant is $(v^2+w^2)/2-(v-w)^2/6$. The average squared increment
here is $pq/N^2$. Substitution proves \eqref{eq:size}.
\end{proof}

In particular, on words of this composition the event in
\eqref{eq:tail} is $\Aev=\{\norm{H}^2\ge R_x+\epsilon_N\}$, where
\begin{equation}\label{eq:event}
 \epsilon_N=\frac{2}{N^4}\left(xM-\frac{N^2pq}{12}
                          +\frac{N^2-1}{24}\right)-R_x
            =O(N^{-2}).
\end{equation}
This error is smaller than the $N^{-1}$ scale on which a change in
the threshold affects the leading constant.

\section{Entropy and the periodic orbit}\label{sec:orbit}

For the potential in \eqref{eq:integrals} write
\[
 g(u)=V'(u),\qquad r(u)=p+g(u)=\frac{pe^u}{q+pe^u},
 \qquad a(u)=V''(u)=r(u)(1-r(u)).
\]
The potential is strictly convex, has minimum $V(0)=0$, and tends to
infinity at both ends. Write $u_-(E)<0<u_+(E)$ for the roots of $V=E$.

\begin{lemma}\label{lem:B}
The functions $A,B$ are smooth in $(p,E)$ for $0<p<1$ and $E>0$.
They satisfy
\[
 2A'=B,\qquad B(0+)=\pi\sqrt{2/(pq)},\qquad B'(E)>0.
\]
At fixed $p$, as $E\to\infty$,
\[
 A(E)\sim\frac{2E^{3/2}}{3pq},\qquad B(E)\sim\frac{2\sqrt E}{pq}.
\]
\end{lemma}

\begin{proof}
The change of variables $w=\sgn(u)\sqrt{2V(u)}$ has a smooth inverse
$U$ depending smoothly on $p$. At the origin this follows by factoring
$u^2$ out of $V$. With $w=\sqrt{2E}\sin v$ we obtain
\begin{equation}\label{eq:periodint}
 B(E)=\sqrt2\int_{-\pi/2}^{\pi/2} U'(\sqrt{2E}\sin v)\,dv .
\end{equation}
This proves the assertion at zero since $U'(0)=1/\sqrt{pq}$.
Tonelli's theorem gives $A(E)=\frac12\int_0^E B(t)\,dt$.
The same change of variables in $A$ gives smoothness in both parameters.

We give the period monotonicity calculation, which uses the expression
in Schaaf's criterion \cite{Schaaf}. Put $b=a'$ and $c=b'$ with
derivatives in $u$. Differentiating $U'=w/g$ away from zero gives,
with the right-hand sides evaluated at $u=U(w)$,
\begin{align*}
 U'''(w)&=\frac{w}{g^5}F,\qquad
 F=2V(3a^2-gb)-3g^2a,\\
 F'-\frac{5b}{3a}F&=\frac{2Vg}{3a}(5b^2-3ac).
\end{align*}
Here $b=a(1-2r)$ and $c=a(1-6a)$, so
$5b^2-3ac=2a^2(1-a)>0$. Thus $F/a^{5/3}$ decreases up to zero
and increases thereafter, with value zero at its minimum.
Since $w$ and $g$ have the same sign, $U''$ is strictly increasing.
Pairing the angles $v$ and $-v$ after differentiation in
\eqref{eq:periodint} proves $B'>0$.

Finally $V(Ez)/E\to\max(qz,-pz)$, and for $E\ge1$ the scaled sublevel
sets lie in a bounded interval by the two linear lower bounds
$V(u)\ge qu+\log p$ and $V(u)\ge-pu+\log q$. Dominated convergence
in $A(E)/E^{3/2}$ gives the stated constant. Since $A'$ increases,
the backward and forward secants from $E$ to $(1\mp\eta)E$ bound
$A'(E)$ from below and above, respectively. Letting $E\to\infty$
and then $\eta\downarrow0$ yields the asymptotic for $B$.
\end{proof}

Let $\mathcal D_p$ consist of centered periodic Lipschitz functions $f$
with $-p\le f'\le q$ almost everywhere. Their entropy cost is
\[
 J_p(f)=\int D(p+f'\Vert p),\qquad
 D(z\Vert p)=z\log\frac{z}{p}+(1-z)\log\frac{1-z}{q},
\]
with continuous endpoint values. We write $J=J_p$ at fixed $p$.
Over any compact subinterval of $0<p<1$, the pairs $(p,f)$ with
$f\in\mathcal D_p$ form a compact set in the product of the usual and
uniform topologies. Indeed, centering and the slope bounds give uniform
bounds and equicontinuity, and the bounds on all difference quotients
pass to uniform limits. Replacing $f'$ by its averages on dyadic blocks
of length $2^{-j}$ gives continuous actions $J_{p,j}$ on this set.
Jensen's inequality makes them increasing in $j$, and their limit is
$J_p$ by $L^1$ convergence of the averages and continuity of $D$.
In particular $J_p(f)$ is jointly lower semicontinuous.

\begin{proposition}\label{prop:orbit}
For $E>0$ put $\lambda=2B(E)^2$ and let $(h,u)$ solve
\begin{equation}\label{eq:ode}
 h'=g(u),\qquad u'=-\lambda h,\qquad
 h(0)=0,\quad u(0)=u_+(E).
\end{equation}
The least period is one, $h\in\mathcal D_p$, and
\begin{equation}\label{eq:orbitvalues}
 \norm{h}^2=R(E),\qquad J(h)=3A(E)/B(E)-E .
\end{equation}
For every $f\in\mathcal D_p$,
\begin{equation}\label{eq:support}
 J(f)\ge J(h)+\frac{\lambda}{2}\bigl(\norm{f}^2-R(E)\bigr),
\end{equation}
with equality precisely for $f=h_\theta$, where
$h_\theta(y)=h(y-\theta)$ for $\theta\in\T$.
\end{proposition}

\begin{proof}
First fix $\lambda>4\pi^2/(pq)$. Compactness gives a maximizer $h$ of
$\lambda\norm{f}^2/2-J(f)$. A sufficiently small multiple of
$\sin(2\pi y)$ gives positive value by $D_{zz}(p\Vert p)=1/(pq)$.
For every admissible $f$, maximality gives
\[
 J(f)-J(h)\ge\frac{\lambda}{2}(\norm{f}^2-\norm{h}^2)
 =\lambda\ip{h}{f-h}+\frac{\lambda}{2}\norm{f-h}^2 .
\]
Thus $h$ also maximizes $\lambda\ip{h}{f}-J(f)$. This linearization
allows us to identify the maximizing slope even at points where the
slope constraint might be active. Choose the constant of integration
in the periodic primitive $u'=-\lambda h$ so that $\int g(u)=0$.
This choice exists and is unique by strict increase and the limits
$-p,q$ of $g$. Integration by parts gives
$\lambda\ip{h}{f}=\int uf'$. The maximum of
$uv-D(p+v\Vert p)$ over $-p\le v\le q$ is $V(u)$, attained only
at $v=g(u)$. This slope has mean zero and therefore has an admissible
centered primitive. It follows that $h'=g(u)$ almost everywhere.
The system now gives smoothness and the first integral
\begin{equation}\label{eq:energy}
 V(u)+\lambda h^2/2=E
\end{equation}
for some $E>0$.

By \eqref{eq:energy}, along each branch between the turning points,
$|u'|=\sqrt{2\lambda(E-V(u))}$. The acceleration $-\lambda g(u)$
is nonzero at each turning point, so the least period is
\begin{equation}\label{eq:period}
 T(E,\lambda)=\sqrt{2/\lambda}\,B(E).
\end{equation}
It must be $1/k$ for an integer $k\ge1$. If $k>1$, the function
$f(y)=h(y/k)$ has the same mean and norm as $h$, and stretches a
single cycle to length one. Its slopes are divided by $k$, strictly
decreasing the action by strict convexity and $D(p\Vert p)=0$.
Thus $T=1$. Lemma~\ref{lem:B} now gives a bijection between the allowed
$\lambda$ and $E>0$. At each energy the turning point $u_+$ fixes a
solution up to translation by uniqueness for the system. Consequently
all its translates maximize the functional and exhaust the maximizers.
Averaging $E-V(u)$ on the two branches gives $\lambda\norm{h}^2/2=A/B$.
Using $\int uh'=\lambda\norm{h}^2$ in $J(h)=\int(uh'-V(u))$ gives
\eqref{eq:orbitvalues}. Comparing the maximal value with the value at
$f$ gives \eqref{eq:support} with its equality statement.
\end{proof}

Lemma~\ref{lem:B} gives $R(0+)=0$ and $R(\infty)=p^2q^2/12$.
Since $J$ is bounded at fixed $p$, sending $E$ to infinity in
\eqref{eq:support} gives $\norm{f}^2\le p^2q^2/12$. The word with
consecutive ones gives a triangular path whose values under uniform
time are uniform on an interval of length $pq$. Its variance attains
the bound, recovering $M$ from \eqref{eq:size}.

\section{The second variation and the energy derivative}\label{sec:spectrum}

Along \eqref{eq:ode} write $a(y)=V''(u(y))$, $a_*=\int a$,
$d=\norm{h'}$ and $e=h'/d$. On $\HH$ let
$\LL f=-(f'/a)'$ with periodic function and flux $f'/a$.
The domain consists of periodic $H^1$ functions in $\HH$ whose flux
also belongs to periodic $H^1$.

\begin{lemma}\label{lem:gap}
The inverse $G$ of $\LL$ on $\HH$ is positive and trace class.
Its largest eigenvalue is $1/\lambda$, simple with eigenvector $e$.
Moreover,
\begin{equation}\label{eq:mlambda}
 m_\lambda:=\ip{h}{(\LL-\lambda)^{-1}_{e^\perp}h}
          =\frac{R'(E)}{8B(E)B'(E)}>0.
\end{equation}
\end{lemma}

\begin{proof}
The slopes of $h$ stay in the interior of the allowed interval.
Since $D_{zz}(p+h'\Vert p)=1/a$, applying \eqref{eq:support} to
$h+tf$, differentiating twice at $t=0$ for smooth $f$, and using
density gives
\begin{equation}\label{eq:form}
 Q(f)=\int\frac{(f')^2}{a}-\lambda\norm{f}^2\ge0
\end{equation}
for every centered periodic $H^1$ function. If $Q(f)=0$, polarization
gives the weak equation $\LL f=\lambda f$ since constant test functions
also give zero. This yields a periodic $H^1$ flux and then smoothness.

To find the periodic solutions of $f'=az$, $z'=-\lambda f$, vary
\eqref{eq:ode} in the initial energy at \emph{fixed} $\lambda$.
Two solution columns are
\[
 v=(h',u')^{\mathsf T},\qquad
 w=\partial_E(h,u)^{\mathsf T}\big|_\lambda .
\]
Their determinant is one initially since $u_+'=1/g(u_+)$, and stays
one because the system has trace zero. Differentiating the return
identity at time $T(E,\lambda)$ from \eqref{eq:period} and evaluating
at the energy with period one gives
\begin{equation}\label{eq:return}
 v(1)=v(0),\qquad w(1)=w(0)-T_E v(0),\qquad
 T_E=B'/B>0.
\end{equation}
Thus only multiples of $v$ are periodic. In particular the nullspace
of $Q$ is spanned by $h'$.

For the inverse, let $P$ denote the orthogonal projection in $L^2$
off $\sqrt a$, and read multiplication by $\sqrt a$ as an operator.
Then
\begin{equation}\label{eq:G}
 G=K\sqrt a\,P\sqrt a\,K^* .
\end{equation}
Indeed, for $f\in\HH$ one has $K^*f(z)=\int_z^1 f(y)\,dy$ and the
derivative of the right-hand side applied to $f$ is
$a(K^*f-a_*^{-1}\int aK^*f)$. It integrates to zero, and the flux
is periodic with derivative $-f$. A centered periodic solution with
constant flux vanishes, proving the inverse formula. The kernel in
\eqref{eq:K} is square integrable, so \eqref{eq:G} is positive and
trace class. The spectral theorem, \eqref{eq:form} and
\eqref{eq:return} give the asserted simple largest eigenvalue.

Now differentiate with respect to $\lambda$ along the
\emph{period-one} family, using dots for this derivative. Smoothness
follows from Lemma~\ref{lem:B} and smooth dependence on initial data.
Both derivatives are periodic and $\dot h$ is centered. Differentiating
the two equations separately gives
\[
 \dot h'/a=\dot u,\qquad \dot u'=-h-\lambda\dot h,\qquad
 (\LL-\lambda)\dot h=h .
\]
Since $\ip{h}{e}=\int (h^2)'/(2d)=0$, the projection of $\dot h$
onto $e^\perp$ is $(\LL-\lambda)^{-1}_{e^\perp}h$. The spectral
gap and $d\lambda/dE=4BB'$ give
\[
 0<m_\lambda=\ip{h}{\dot h}
     =\tfrac12\frac{dR}{d\lambda}=\frac{R'}{8BB'} .
\]
\end{proof}

Together with the endpoint limits, Lemma~\ref{lem:gap} proves the
assertion about $R$ in Theorem~\ref{thm:main}.
The implicit function theorem makes $E(p,x)$ smooth. Henceforth take
$E=E(p,x)$ and $I=I_p(x)=J(h)$. By \eqref{eq:support}, $I$ is the
minimum of $J(f)$ over $\norm{f}^2\ge R_x$ in $\mathcal D_p$, attained
exactly on the orbit of $h$. Differentiating
\eqref{eq:orbitvalues} using $2A'=B$ gives $dJ(h)/dE=B^2R'$.
This proves \eqref{eq:slope} and strict convexity by Lemma~\ref{lem:B}.

Fix a compact parameter set $\mathcal K\subset(0,1)^2$. All estimates
below are uniform on $\mathcal K$ and over $\theta\in\T$ unless
otherwise specified. Translates are indicated by a subscript $\theta$,
often suppressed. Smooth dependence gives uniform bounds on the orbit
and its derivatives, with $a,d,\lambda$ bounded away from zero.
Formula \eqref{eq:G} gives norm continuity of $G$. By compactness and
simplicity of its largest eigenvalue there is a $\gamma>0$ such that
\begin{equation}\label{eq:gap}
 \ip{f}{Gf}\le\frac{\norm{f}^2}{\lambda+4\gamma}
 \qquad(f\in\HH,\ f\perp e).
\end{equation}
We use $C_0,C_1,\ldots$ or $C$ for finite bounds, which may change
between estimates. The prefactor will always carry its arguments.

\section{Localization and integration over the phase}\label{sec:phase}

Under $\PP_0$ let the bits be independent Bernoulli variables of
parameter $p$, and put $Z=\sum_i(\xi_i-p)$. Use $H=K(\xi-p)$ and
$\Aev$ from \eqref{eq:event} also for these unrestricted words.
Conditioning on $Z=0$ gives the word measure of Proposition~\ref{prop:word}.

\begin{lemma}\label{lem:localize}
For each $\rho>0$ there is $c_\rho>0$ such that for all large $N$,
\begin{equation}\label{eq:localize}
 \PP_0\bigl(Z=0,\ \Aev,\ \min_{\theta\in\T}\norm{H-h_\theta}
             \ge\rho\bigr)\le e^{-N(I+c_\rho)} .
\end{equation}
\end{lemma}

\begin{proof}
Consider triples $(p,x,f)$ with $(p,x)\in\mathcal K$,
$f\in\mathcal D_p$, $\norm{f}^2\ge R_x$ and
$\min_\theta\norm{f-h_\theta}\ge\rho$. This set is compact and
\eqref{eq:support} makes $J_p(f)-I$ strictly positive there.
If it is empty, the discrete event is eventually empty by compactness
and \eqref{eq:event}. Otherwise choose $c_\rho>0$ smaller than a
quarter of the minimum excess. The increasing open sets
$\{J_{p,j}>I+3c_\rho\}$ cover the compact set, so one fixed dyadic
level suffices. Round its block endpoints down to the word mesh.
On the discrete event the resulting block action exceeds $I+2c_\rho$
for large $N$. Indeed, a violating subsequence would have a uniform
limit in the compact set, and the finitely many block lengths and
difference quotients converge to those on the fixed dyadic partition.

A block of $n$ bits with $k$ ones has probability at most
$\exp\{-nD(k/n\Vert p)\}$ for its count, by comparison with Bernoulli
parameter $k/n$. Multiplying over blocks and summing over polynomially
many vectors of counts gives \eqref{eq:localize}.
\end{proof}

Choose a continuous nonnegative $\kappa$ supported on $[-1,1]$ with
integral one. To count each path close to the orbit once, set
\begin{align}
 F(\theta)&=\ip{H}{h_\theta'},\qquad
 F'(\theta)=-\ip{H}{h_\theta''},\nonumber\\
 L_N(H)&=\int_\T \ind_{\{\norm{H-h_\theta}\le\delta\}}
    \sqrt N\,\kappa(\sqrt N F(\theta))F'(\theta)\,d\theta .
 \label{eq:phase}
\end{align}
Primes on translated paths denote spatial derivatives.

\begin{lemma}\label{lem:phase}
For every sufficiently small fixed $\delta>0$ one can choose $\rho>0$
so that $L_N(H)=1$ whenever $\norm{H-h_\phi}<\rho$ for some $\phi$
and $N$ is large. Moreover $F'>0$ throughout the distance cutoff in
\eqref{eq:phase}.
\end{lemma}

\begin{proof}
Integration by parts gives
\[
 F'(\theta)=d^2-\ip{H-h_\theta}{h_\theta''}.
\]
This proves positivity for small $\delta$. On a uniform arc of radius $b<1/2$
about $\phi$ it has a positive lower bound for all such $H$ if $\rho$
is small. Outside this arc $\norm{h_\theta-h_\phi}$ has a uniform
positive lower bound by compactness and least period one. Take $\delta$
and $\rho$ small enough to exclude this region. On a smaller fixed arc
the distance cutoff equals one for $\rho<\delta/2$, and the endpoint
values of $F$ bracket zero with a uniform margin after reducing $\rho$,
since $|F(\phi)|\le\rho d$. Monotonicity and the substitution
$z=\sqrt N F(\theta)$ give the identity, since the image of the
smaller arc under this substitution contains $[-1,1]$ and the rest
of the larger arc makes no contribution. We also obtain uniqueness
of the phase minimizing $\norm{H-h_\theta}$ in this neighborhood.
Every minimum lies in the larger arc and satisfies $F(\theta)=0$,
since $F$ is the derivative of $\norm{H-h_\theta}^2/2$.
\end{proof}

On $Z=0$ we have
$|L_N(H)|\le C\sqrt N$. Thus inserting $L_N$ into the probability
of $\{Z=0\}\cap\Aev$ costs at most $C\sqrt N e^{-N(I+c_\rho)}$ by
Lemma~\ref{lem:localize}.

For each phase, suppress the subscript and define a product law
$\PP_1$ with success probabilities $r_i=r(u_i)$, where
$u_i=N\int_{J_i}u$. Define
\begin{equation}\label{eq:YW}
 Y=\sqrt N(H-h),\qquad W=\sum_i u_i(\xi_i-p)-N\int uh'.
\end{equation}
On $Z=0$ we have $W=N\int u(H'-h')$ by \eqref{eq:YW}, and the
boundary term vanishes by periodicity. Integration by parts and
\eqref{eq:ode} then give
\begin{equation}\label{eq:radial}
 W=\lambda\sqrt N\ip{h}{Y},\qquad
 \Aev=\{W+\lambda\norm{Y}^2/2\ge b_N\}.
\end{equation}
Here $b_N=N\lambda\epsilon_N/2=O(N^{-1})$ by \eqref{eq:event}.
For every smooth function $\varphi$ with uniformly bounded second
derivative on the range of $u$, Taylor expansion gives
\begin{equation}\label{eq:quadrature}
 \sum_i\varphi(u_i)=N\int\varphi(u)+O(N^{-1}).
\end{equation}
Indeed $|u-u_i|\le C/N$ on $J_i$ and the linear terms integrate to
zero on each cell. Applying \eqref{eq:quadrature} to $V$ and using
$I=\int(uh'-V(u))$, we obtain
\begin{equation}\label{eq:tilt}
 \log\frac{d\PP_0}{d\PP_1}
 =\sum_i\bigl(V(u_i)-u_i(\xi_i-p)\bigr)
 =-NI-W+O(N^{-1}).
\end{equation}
The error is deterministic. At this phase $\sqrt N F=\ip{Y}{h'}$ and
$F'=d^2-\ip{Y}{h''}/\sqrt N$.

For each phase let $\mu_N$ be the measure on $\R\times\HH$ given by
\begin{equation}\label{eq:measure}
 \mu_N(\Psi)=N\EE_1\bigl[\ind_{\{Z=0\}}\Psi(W,Y)\bigr].
\end{equation}
With the orbit data and the tilted law taken at phase $\theta$, put
\begin{align}
 J_N(\theta)={}&\int \ind_{\{\norm{y}\le\delta\sqrt N\}}
 \kappa(\ip{y}{h'})\left(d^2-\frac{\ip{y}{h''}}{\sqrt N}\right)
 \nonumber\\
 &\qquad{}\times e^{-w}\ind_{\{w+\lambda\norm{y}^2/2\ge b_N\}}
       \,\mu_N(dw,dy).
 \label{eq:JN}
\end{align}
Inserting \eqref{eq:phase} into the probability and using
\eqref{eq:radial} and \eqref{eq:tilt} at each phase, we obtain
\begin{equation}\label{eq:phaseaverage}
 e^{NI}\PP_0(Z=0,\Aev)
 =\frac{\sqrt N}{N}\int_\T e^{\eta_N(\theta)}J_N(\theta)\,d\theta
   +O\bigl(\sqrt N e^{-Nc_\rho}\bigr),
\end{equation}
where $\sup_\theta|\eta_N(\theta)|=O(N^{-1})$. The numerator $\sqrt N$
comes from the phase substitution and the denominator $N$ from
\eqref{eq:measure}. The error follows from Lemma~\ref{lem:localize}.

\section{A mixed local limit for the tilted word}\label{sec:local}

The endpoint $Z$ is integer-valued, while the coefficients in $W$
vary with the position in the word. Formula \eqref{eq:JN} requires
a local estimate at a single value of $Z$ and on bounded intervals
of $W$, with the entire fluctuation $Y$ retained. We first prove
this estimate for bounded continuous tests. Section~\ref{sec:weight}
treats the unbounded weight in \eqref{eq:JN}.

In each limiting assertion we allow any convergent sequence of
$(p,x,\theta)$ in $\mathcal K\times\T$ and use the limiting data on
the right-hand side. Let $\mathcal W$ be isonormal Gaussian noise on
real $L^2[0,1]$, so that $\EE\mathcal W(f)\mathcal W(g)=\ip{f}{g}$.
Set
\begin{equation}\label{eq:gaussian}
 Z_g=\mathcal W(\sqrt a),\qquad U_g=\mathcal W(u\sqrt a),\qquad
 \ip{Y_g}{f}=\mathcal W(\sqrt a\,K^*f)\quad(f\in\HH).
\end{equation}
The coordinate variances of $Y_g$ are summable by \eqref{eq:K}.
The pair $(Z_g,U_g)$ has a nonsingular density $f_g$ since $u$ is
nonconstant. Conditioning at zero is understood by projecting the
noise inputs off the span of $\sqrt a,u\sqrt a$.

\begin{proposition}[Mixed local limit]\label{prop:local}
For every nonnegative continuous compactly supported $\chi$ on $\R$,
\begin{equation}\label{eq:local}
 \chi(w)\mu_N(dw,dy)\Longrightarrow
 \chi(w) f_g(0,0)\,dw\,\Law(Y_g\mid Z_g=U_g=0)(dy)
\end{equation}
weakly as finite measures on $\R\times\HH$, with the norm topology
on $\HH$. In particular, for a fixed bounded interval $D$ of positive
length,
\begin{align}
 N\PP_1(Z=0,\ W\in D)&\longrightarrow |D| f_g(0,0),\nonumber\\
 \Law_1(Y\mid Z=0,\ W\in D)&\Longrightarrow
             \Law(Y_g\mid Z_g=U_g=0).
 \label{eq:condpath}
\end{align}
\end{proposition}

\begin{proof}
\emph{Concentration for the two scalar variables.}
We first prove a concentration estimate valid also after further
changes of the success probabilities. Let $\mathcal I$ consist of all
indices or of either parity, and allow arbitrary independent bits with
probabilities in $[c,1-c]$ for fixed $0<c<1/2$. The modulus of the
characteristic function of $(\sum_{\mathcal I}\xi_i,\sum_{\mathcal I}
u_i\xi_i)$ at $(\alpha,\beta)$ is at most
\begin{equation}\label{eq:fourier}
 \exp\left\{-c_1\sum_{i\in\mathcal I}
       \dist(\alpha+\beta u_i,2\pi\Z)^2\right\}.
\end{equation}
This follows by squaring each factor and using the lower bound for
$|\sin(v/2)|$ in terms of $\dist(v,2\pi\Z)$.

On $[-\pi,\pi]\times[-L,L]$ for fixed $L$, the sum in
\eqref{eq:fourier} is at least $c_2N(\alpha^2+\beta^2)$ near zero and
at least $c_L N$ outside that neighborhood. Indeed, after division by
$N$ the Riemann sums approximate the corresponding integral with $u(y)$,
times one or one half, uniformly in the parameters and frequencies.
Vanishing of the integral forces $\alpha+\beta u$ to be a constant
in $2\pi\Z$, which implies $(\alpha,\beta)=(0,0)$. Near the origin
the distances are absolute values, and the normalized quadratic forms
are uniformly positive definite by the same nonconstancy and compactness.
Adding phases $v_i/\sqrt N$ with uniformly bounded $v_i$ to the
arguments of the distances preserves half of each lower bound up to
an additive constant, by the triangle inequality.

To estimate the joint probability of an exact count and a unit interval
for the second sum, invert the count on $[-\pi,\pi]$ and majorize the
interval indicator by a constant times $(\sin z/z)^2$, centered at its
midpoint. The latter has bounded Fourier transform supported on
$[-2,2]$ by convolution. Thus for any integer $k$ and unit interval
$J_0$, writing $\PP$ for the current product law,
\begin{equation}\label{eq:concentration}
 \PP\left(\sum_{i\in\mathcal I}\xi_i=k,\quad
             \sum_{i\in\mathcal I} u_i\xi_i\in J_0\right)
 \le \frac{C}{N}.
\end{equation}
Indeed the integral of the bound in \eqref{eq:fourier} over
$[-\pi,\pi]\times[-2,2]$ is $O(N^{-1})$ in the Gaussian region
and exponentially small elsewhere. In particular,
\begin{equation}\label{eq:unit}
 \mu_N\{w\in J_0\}\le C .
\end{equation}

\emph{Fourier inversion with path coordinates.}
Write $\bar k_i=N\int_{J_i}k_z\,dz$ and $a_i=r_i(1-r_i)$. Then
\begin{equation}\label{eq:sum}
 Y=y_N+N^{-1/2}\sum_i\bar k_i(\xi_i-r_i),\qquad
 \norm{y_N}+\norm{y_N'}_\infty=O(N^{-1/2}),
\end{equation}
where $y_N=\EE_1 Y$. The derivative estimate follows from
$r_i-r(u(y))=O(N^{-1})$ on the cell. Applying \eqref{eq:quadrature}
to $g$ and $u\mapsto ug(u)$ gives
\[
 \EE_1 Z=\sum_i g(u_i)=O(N^{-1}),\qquad
 \EE_1 W=\sum_i u_i g(u_i)-N\int ug(u)=O(N^{-1}).
\]
For fixed $b,c'\in\R$ and $f\in\HH$ put
$v_i=b+c'u_i+\ip{\bar k_i}{f}$. Expanding centered Bernoulli
characteristic functions at $v_i/\sqrt N$, with logarithms taken near
one for the individual factors, gives
\begin{align*}
 \log\EE_1\exp\left\{\frac{\mathrm i(bZ+c'W)}{\sqrt N}
                         +\mathrm i\ip{Y}{f}\right\}
 &=-\frac{1}{2N}\sum_i a_i v_i^2+O(N^{-1/2})\\
 &\longrightarrow -\frac12\int a(b+c'u+K^*f)^2 .
\end{align*}
Indeed, all $v_i$ are bounded for fixed $b,c',f$, so the sum of the
third-order remainders is $O(N^{-1/2})$. The cell approximations
converge since $\norm{k_z-k_{z'}}^2=|z-z'|(1-|z-z'|)$.

Take a Schwartz function $\psi$ with compactly supported transform
$\widehat\psi(\beta)=\int_\R e^{-\mathrm i\beta w}\psi(w)\,dw$.
Fourier inversion yields
\begin{align*}
 &\mu_N\bigl(\psi(w)e^{\mathrm i\ip{y}{f}}\bigr)\\
 &\quad=\frac{N}{(2\pi)^2}\int_{-\pi}^{\pi}\int_\R
  \widehat\psi(\beta)\,
  \EE_1 e^{\mathrm i\alpha Z+\mathrm i\beta W+\mathrm i\ip{Y}{f}}
  \,d\beta\,d\alpha .
\end{align*}
The added phases in \eqref{eq:fourier} are
$\ip{\bar k_i}{f}/\sqrt N$. The contribution away from the origin is
exponentially small. Near zero put $(\alpha,\beta)=(b,c')/\sqrt N$.
The Jacobian cancels $N$ in front of the integral, and the rescaled
integrand is bounded by $C_f\|\widehat\psi\|_\infty
\exp\{-c_7(b^2+(c')^2)\}$. The expansion above and dominated
convergence give
\begin{align*}
 &\lim_{N\to\infty}\mu_N\bigl(\psi(w)e^{\mathrm i\ip{y}{f}}\bigr)\\
 &\quad=\frac{\widehat\psi(0)}{(2\pi)^2}
   \int_{\R^2}\exp\left\{-\frac12\int a(b+c'u+K^*f)^2\right\}
           \,db\,dc'\\
 &\quad=\widehat\psi(0) f_g(0,0)
 \EE\bigl[e^{\mathrm i\ip{Y_g}{f}}\mid Z_g=U_g=0\bigr].
\end{align*}
For the second equality, project $\sqrt a\,K^*f$ onto the span of
$\sqrt a,u\sqrt a$ and its orthogonal complement. The first projection
translates the two integration variables. The squared norm of the
second is the conditional variance of $\ip{Y_g}{f}$.

The transform limit extends to continuous compactly supported $\psi$.
Convolving with a Schwartz approximate identity of compact Fourier
support gives convergence in $\sum_{j\in\Z}\sup_{[j,j+1]}|\cdot|$
by uniform approximation on an enlarged support and rapid decay
outside it. Thus \eqref{eq:unit} controls the errors. Taking
$\psi(w)=\chi(w)e^{\mathrm i\beta_0w}$ for $\chi\ge0$ proves weak
convergence for every finite-dimensional projection by the continuity
theorem for characteristic functions, including convergence of masses.

\emph{Tightness after localization.}
The factor $N$ in \eqref{eq:measure} makes an unconditional bound on the
projection error insufficient on its own. We reserve half the bits to
enforce the two scalar restrictions. Let $P_m$ average
on $m$ equal intervals and $Q_m=1-P_m$. Since $k_z$ has one jump,
$\norm{Q_m k_z},\norm{Q_m\bar k_i}\le m^{-1/2}$. Also
$\norm{Q_m y_N}\le C/(m\sqrt N)$. We claim that for $\ell\ge0$,
\begin{equation}\label{eq:projection}
 \mu_N\{w\in J_0,\ \norm{Q_m y}\ge\ell\}
     \le C e^{-c_3m\ell^2}.
\end{equation}
Split the projected random sum in \eqref{eq:sum} by parity.
The expected norm of either sum is at most $m^{-1/2}$ by second
moments. Changing one bit changes the norm by at most $(Nm)^{-1/2}$.
In the martingale that reveals these bits successively, each difference
therefore has conditional range of length at most $(Nm)^{-1/2}$.
Its conditional log moment generating function at $t$ is at most
$t^2/(8Nm)$, by integrating twice the variance bound of one quarter
the squared range under exponential tilting. Multiplication and
optimization bound the probability of exceeding the expected norm by
$v>0$ by $e^{-2mv^2}$.

For $\ell\ge C_0/\sqrt m$ with $C_0$ large, one parity must have
projected norm at least $\ell/3$ on the event in \eqref{eq:projection}.
Write $A_j$ for this large-norm event on parity $j$, $j=0,1$.
Conditionally on the bits of that parity, $Z=0$ and $W\in J_0$
specify a count and a translated interval on the other parity.
By \eqref{eq:concentration},
\[
 N\PP_1(A_j,\ Z=0,\ W\in J_0)
 \le C\PP_1(A_j)
 \le C\exp\{-2m(\ell/3-m^{-1/2})^2\}.
\]
Summing over $j$ gives \eqref{eq:projection} in this range, and
\eqref{eq:unit} covers smaller $\ell$.

Integrating \eqref{eq:projection} gives
$\int\chi(w)\norm{Q_m y}\,\mu_N(dw,dy)\le C_\chi m^{-1/2}$.
For the limiting conditional law the corresponding second moment
satisfies
\[
 \EE\bigl[\norm{Q_m Y_g}^2\mid Z_g=U_g=0\bigr]
 \le\int_0^1 a(z)\norm{Q_m k_z}^2\,dz\le a_*/m
\]
by contraction under the conditioning projection. Hence replacing $y$
by $P_m y$ in a bounded Lipschitz test costs $O(m^{-1/2})$ on both
sides of \eqref{eq:local}. First let $N\to\infty$ at fixed $m$ and
then let $m\to\infty$. Bounded Lipschitz tests determine weak convergence
on this separable metric space. Finally choose $\chi=1$ on $\overline D$.
The limiting measure gives zero mass to $\partial D\times\HH$, so we
may restrict to $D\times\HH$ and divide by its limiting positive mass
to obtain \eqref{eq:condpath}.
\end{proof}

\section{Control of the quadratic weight}\label{sec:weight}

The likelihood factor $e^{-W}$ grows for negative $W$, and the event
in \eqref{eq:radial} allows $-W$ to be as large as
$\lambda\norm{Y}^2/2-b_N$. The phase cutoff in \eqref{eq:phase}
bounds the component in the direction $e$. On the remaining subspace
the gap in \eqref{eq:gap} allows a strictly larger quadratic exponent.

\begin{lemma}\label{lem:moderate}
For sufficiently small fixed $\delta>0$, all large $N$, every unit
interval $J_0$ and all $\ell\ge0$,
\begin{equation}\label{eq:moderate}
 \mu_N\bigl\{w\in J_0,\ |\ip{y}{h'}|\le1,\,
          \ell\le\norm{y}\le\delta\sqrt N\bigr\}
 \le C\exp\left\{-\frac{\lambda+\gamma}{2}\ell^2\right\}.
\end{equation}
\end{lemma}

\begin{proof}
For a unit vector $v\in\HH$ orthogonal to $e$, put
$s_i=\ip{\bar k_i}{v}$ and $c_v=\sum_i a_i s_i/\sum_i a_i$.
Uniformly in these vectors,
\begin{equation}\label{eq:var}
 \frac1N\sum_i a_i(s_i-c_v)^2
   =\ip{v}{Gv}+o(1)\le\frac{1}{\lambda+3\gamma}
\end{equation}
for large $N$. Indeed, on $J_i$ we have
$|s_i-K^*v(z)|\le N^{-1/2}$ by the bound on $\norm{k_z-k_{z'}}$,
and $|a_i-a(z)|\le C/N$. Also $a_*$ is bounded below. Thus the
discrete weighted variance differs from
$\int a(K^*v-a_*^{-1}\int aK^*v)^2$ by $O(N^{-1/2})$ uniformly.
The claim follows from \eqref{eq:G} and \eqref{eq:gap}.

On $Z=0$, \eqref{eq:sum} and the endpoint mean estimate imply
\[
 \ip{Y}{v}=D_v+O(N^{-1/2}),\qquad
 D_v=N^{-1/2}\sum_i(s_i-c_v)(\xi_i-r_i).
\]
Subtracting $c_v$ uses the count constraint to obtain the variance
in \eqref{eq:var}. Since $|s_i-c_v|\le2$, a Taylor expansion gives,
for $0\le t\le c_4\sqrt N$ and sufficiently small fixed $c_4>0$,
\[
 \log\EE_1 e^{tD_v}
 \le\frac{t^2}{2(\lambda+3\gamma)}+\frac{Ct^3}{\sqrt N}
 \le\frac{t^2}{2(\lambda+2\gamma)} .
\]
Under the probability law $\PP_{v,t}$ with density proportional to
$e^{tD_v}$ the bits remain independent, and their log odds change by
at most $2c_4$. Thus \eqref{eq:concentration} applies with the same
coefficients $u_i$ and a possibly smaller lower bound on both bit
probabilities. On $Z=0$, the inequality $\ip{Y}{v}\ge b$ implies
$D_v\ge b-C/\sqrt N$. Undoing the tilt gives
\begin{equation}\label{eq:direction}
 \begin{aligned}
 &\mu_N\{w\in J_0,\ \ip{y}{v}\ge b\}\\
 &\quad\le N\PP_{v,t}(Z=0,W\in J_0)
        \,e^{-tb+Ct/\sqrt N}\EE_1 e^{tD_v}\\
 &\quad\le C\exp\left\{-tb+\frac{t^2}{2(\lambda+2\gamma)}
                          +\frac{Ct}{\sqrt N}\right\}.
 \end{aligned}
\end{equation}

Choose $\eta\in(0,1/3)$ small enough that
$(1-3\eta)^2(\lambda+2\gamma)\ge\lambda+\gamma$ uniformly.
Fix $m$ large enough that $2c_3m\eta^2\ge\sup_{\mathcal K}\lambda+\gamma$.
Estimate \eqref{eq:projection} covers $\norm{Q_m y}\ge\eta\ell$.
Otherwise, let $\Pi$ project off $e$ and set $S=\Pi P_m\HH$.
The phase constraint gives
\[
 \dist(y,S)\le\norm{y-\Pi P_m y}
 \le 1/d+\eta\ell .
\]
For large $\ell$ the projection of $y$ on $S$ thus has norm at least
$(1-2\eta)\ell$. A maximal $\eta$-separated subset of the unit sphere
of $S$ has cardinality at most $(1+2/\eta)^m$, by packing disjoint
balls of radius $\eta/2$. Some member $v$ within $\eta$ of the
normalized projection satisfies $\ip{y}{v}\ge b=(1-3\eta)\ell$.
Use \eqref{eq:direction} with $t=(\lambda+2\gamma)b$. Reducing
$\delta$ ensures $t\le c_4\sqrt N$ whenever $\ell\le\delta\sqrt N$.
Summation over the net then costs at most
\[
 C(1+2/\eta)^m
    \exp\{-\tfrac12(\lambda+2\gamma)(1-3\eta)^2\ell^2\}
 \le C'\exp\{-\tfrac12(\lambda+\gamma)\ell^2\}.
\]
Here $m,\eta$ are independent of $N$ and the phase.
Bounded $\ell$ are covered by \eqref{eq:unit},
and the event is empty for $\ell>\delta\sqrt N$.
\end{proof}

We now fix $\delta$ small enough for Lemmas~\ref{lem:phase}
and~\ref{lem:moderate} and return to \eqref{eq:JN}.
Let $\nu_{N,\theta}$ denote the measure obtained by multiplying
$\mu_N$ by the integrand in \eqref{eq:JN}, so that its mass is
$J_N(\theta)$. This is a positive measure by Lemma~\ref{lem:phase}.
Write $\mathcal G_\theta=\Law(Y_g\mid Z_g=U_g=0)$ at the given
phase.

\begin{proposition}\label{prop:weighted}
Along each convergent parameter and phase sequence as in
Proposition~\ref{prop:local}, $\nu_{N,\theta}$ converges weakly
as a finite measure to
\begin{equation}\label{eq:weightedmeasure}
 d^2 f_g(0,0)\,\kappa(\ip{y}{h'}) e^{-w}
 \ind_{\{w+\lambda\norm{y}^2/2\ge0\}}\,dw\,\mathcal G_\theta(dy).
\end{equation}
In particular,
\begin{equation}\label{eq:weighted}
 J_N(\theta)\longrightarrow
 d^2 f_g(0,0)\,
 \EE\left[\kappa(\ip{Y_g}{h'})e^{\lambda\norm{Y_g}^2/2}
                     \,\middle|\, Z_g=U_g=0\right].
\end{equation}
\end{proposition}

\begin{proof}
On $n\le\norm{y}<n+1$ the integrand in \eqref{eq:JN} can be nonzero only for
$w\ge-1-\lambda(n+1)^2/2$. All factors except $e^{-w}$ are bounded
on the support. Sum \eqref{eq:moderate} over integer unit intervals
$[j,j+1)$ above this lower bound, including the first intersecting
interval, with weights $e^{-j}$. The absolute contribution of the
shell is at most
\[
 C\exp\left\{\tfrac12\lambda(n+1)^2
                          -\tfrac12(\lambda+\gamma)n^2\right\}
 \le C'\exp\{-\gamma n^2/4\},
\]
since $\lambda$ is uniformly bounded. This controls the large norms
uniformly. For $\norm{y}\le L_0$ there is no contribution below
$w=-1-\tfrac12 L_0^2\sup_{\mathcal K}\lambda$, and the contribution
from $w>L$ is $O(e^{-L})$ for $L>0$ by \eqref{eq:unit}.

Take a bounded continuous nonnegative test function of $(w,y)$
and insert continuous compactly supported cutoffs in the scalar
variables $\norm{y}$ and $w$. On the bounded
region the norm cutoff at $\delta\sqrt N$ is eventually one, and
all continuous factors and the argument of the threshold indicator
converge uniformly. For fixed $\tau>0$ and all sufficiently large $N$,
continuous ramps in the limiting variable $w+\lambda\norm{y}^2/2$
bound the indicator from below and above and agree outside the strip
$|w+\lambda\norm{y}^2/2|\le 2\tau$. Before multiplication by the
bounded factors the limiting mass of this strip is at most
$4\tau f_g(0,0)$ by integration in $w$. Thus Proposition~\ref{prop:local}
and then $\tau\downarrow0$ give convergence with these cutoffs.
Let the cutoffs increase to one. The uniform tail bounds control
the error by the supremum of the test function times a quantity
tending to zero. Monotone convergence on the limiting side, first
for the constant test one, proves finiteness and weak convergence
to \eqref{eq:weightedmeasure}. Integrating $e^{-w}$ from
$-\lambda\norm{y}^2/2$ to infinity gives \eqref{eq:weighted}.
\end{proof}

\section{Evaluation of the prefactor}\label{sec:det}

\subsection{Gaussian conditioning}

Conditioning the noise in \eqref{eq:gaussian} on $Z_g=0$ projects
its inputs off $\sqrt a$. The resulting covariance of $Y_g$ is
therefore $G$ by \eqref{eq:G}.
Moreover $\lambda K^*h=u-u(1)$, whence
$U_g=\lambda\ip{h}{Y_g}+u(1)Z_g$. Set
\[
 m_0=\ip{h}{Gh},\qquad
 D_*=\det\bigl((1-\lambda G)|_{e^\perp}\bigr)
     =\prod_{\sigma\ne1/\lambda}(1-\lambda\sigma),
\]
where $\sigma$ runs over the eigenvalues of $G$ with multiplicities.
Trace summability and \eqref{eq:gap} give $D_*>0$. The variance of
$Z_g$ is $a_*$ and the conditional variance of $U_g$ given $Z_g=0$
is $\lambda^2 m_0$. Hence
\begin{equation}\label{eq:density}
 f_g(0,0)=\frac{1}{2\pi\lambda\sqrt{a_*m_0}} .
\end{equation}
Under the endpoint conditioning the $e$ coordinate is independent
of the orthogonal part and has variance $1/\lambda$. Since $h\perp e$,
conditioning further on $U_g=0$ leaves this coordinate unchanged.
Its contribution to the expectation in \eqref{eq:weighted} is
\begin{equation}\label{eq:phasefactor}
 \sqrt{\frac{\lambda}{2\pi}}\int_\R\kappa(d\,z)\,dz
    =\frac{1}{d}\sqrt{\frac{\lambda}{2\pi}}.
\end{equation}

Let $Y_\perp$ have the law of the orthogonal part given
only $Z_g=0$. Weighting by $\exp(\lambda\norm{Y_\perp}^2/2)$ gives
mass $D_*^{-1/2}$ and, after normalization, a centered Gaussian of
covariance $(\LL-\lambda)^{-1}_{e^\perp}$. Indeed the independent
coordinates of variance $\sigma$ acquire variance
$\sigma/(1-\lambda\sigma)$, and monotone convergence gives the product
of the normalizing factors. The variance of $\ip{h}{Y_\perp}$ changes
from $m_0$ to $m_\lambda$. Taking the ratio of the two scalar densities
at zero yields
\begin{equation}\label{eq:orthfactor}
 \EE\left[e^{\lambda\norm{Y_\perp}^2/2}
            \,\middle|\,\ip{h}{Y_\perp}=0\right]
    =D_*^{-1/2}\sqrt{\frac{m_0}{m_\lambda}} .
\end{equation}
To justify evaluation at zero, conditional on $\ip{h}{Y_\perp}=z$
the vector is a fixed Gaussian residual plus $zGh/m_0$.
The residual covariance is bounded above by $G|_{e^\perp}$, so
\eqref{eq:gap} and trace summability allow a slightly larger exponent
in the Gaussian integral. The inequality
$2ab\le\eta a^2+b^2/\eta$ then gives domination for bounded $z$.
Continuity extends the density ratio identity from almost every $z$
to zero. The same domination applies after multiplication by any
bounded continuous test of $Y_\perp$. Thus the normalized weighted
law at zero is the Gaussian with covariance
$(\LL-\lambda)^{-1}_{e^\perp}$ conditioned on $\ip{h}{Y_\perp}=0$.

Combining \eqref{eq:density}--\eqref{eq:orthfactor}, the limit of
$J_N(\theta)$ is
\begin{equation}\label{eq:limitJN}
 \frac{d}{(2\pi)^{3/2}\sqrt{\lambda a_*m_\lambda D_*}} .
\end{equation}
Translation conjugates $\LL$ and its inverse, so this value is
independent of phase.

\subsection{The periodic determinant}

We calculate the determinant with the translation eigenvalue removed.
For general Sturm--Liouville determinant formulas with zero modes see
Kirsten and McKane \cite{KirstenMcKane}. The following derivation keeps
track of the constant eigenfunction of the full periodic problem as
well as the translation mode.

\begin{lemma}\label{lem:det}
At the period-one orbit,
\begin{equation}\label{eq:D}
 D_*=\frac{d^2 B'(E)}{a_* B(E)} .
\end{equation}
\end{lemma}

\begin{proof}
Work at phase zero. For a spectral parameter $\mu$ let $S_\mu(y)$
propagate $f'=az,\ z'=-\mu f$ from the identity matrix. Write
$S=S_\mu$, $M_\mu=S_\mu(1)$ and
$\Delta(\mu)=\det(I_2-M_\mu)=2-\tr M_\mu$, since $\det S=1$.
With $\mathbf i,\mathbf j$ the two standard columns of $\R^2$,
variation of constants gives
\begin{equation}\label{eq:variation}
 M_\mu'=M_\mu\int_0^1 S^{-1}(-\mathbf j\mathbf i^{\mathsf T})S\,dy .
\end{equation}
At $\mu=0$ the matrix $S$ is an upper triangular shear with entry
$\int_0^y a$. It commutes with $M_0$, so cyclicity of trace in
\eqref{eq:variation} gives
$\Delta(0)=0$ and $\Delta'(0)=\mathbf i^{\mathsf T}M_0\mathbf j=a_*$.

For $0<\mu<\lambda$ any periodic homogeneous solution has zero mean
by integration of $z'=-\mu f$, and then vanishes by \eqref{eq:form}.
Thus $I_2-M_\mu$ is invertible. On the full periodic space, including
constants, the resolvent $(\LL-\mu)^{-1}$ has kernel
\[
 \mathbf i^{\mathsf T} S(y)
 \left[(I_2-M_\mu)^{-1}M_\mu+\ind_{\{t<y\}}I_2\right]
 S(t)^{-1}(-\mathbf j).
\]
Indeed, for input $b$ the second equation becomes $z'=-\mu f-b$.
The integral of the forcing gives the indicator term, and the periodic
boundary condition determines the initial vector in the first term.
The kernel is continuous across the diagonal since
$\mathbf i^{\mathsf T}\mathbf j=0$.

Its trace is the integral of the diagonal. To see this, compress to
functions constant on equal cells. The compressed traces converge to
the diagonal integral by continuity of the kernel. They converge to
the full trace by strong convergence of the projections and dominated
convergence in the eigenbasis, since the eigenvalues $-1/\mu$ and
$\sigma/(1-\mu\sigma)$ are absolutely summable. Using
\eqref{eq:variation} on the diagonal therefore gives
\begin{align*}
 -\frac{1}{\mu}+\sum_\sigma\frac{\sigma}{1-\mu\sigma}
 &=\tr\bigl((I_2-M_\mu)^{-1}M_\mu'\bigr)
 =-\frac{\Delta'(\mu)}{\Delta(\mu)} .
\end{align*}
Here the sum includes the top eigenvalue. In particular,
\[
 \frac{d}{d\mu}\log\frac{\Delta(\mu)}{\mu}
   =-\sum_\sigma\frac{\sigma}{1-\mu\sigma}.
\]
The quotient is positive by its limit $a_*$ at zero and the absence
of a periodic eigenvalue in $(0,\lambda)$. On each interval
$[0,\mu_0]$ with $\mu_0<\lambda$ the series is uniformly absolutely
convergent. Integrating from zero gives
\begin{equation}\label{eq:product}
 \Delta(\mu)=\mu a_*\prod_\sigma(1-\mu\sigma)
 \qquad(0<\mu<\lambda).
\end{equation}

At $\mu=\lambda$ use the fundamental matrix $F=[v,w]$ from
\eqref{eq:return}. In the fixed basis $F(0)$ the return matrix and
its spectral derivative are
\[
 J_0=\begin{pmatrix}1&-T_E\\0&1\end{pmatrix},
 \qquad J_0\int_0^1 F^{-1}(-\mathbf j\mathbf i^{\mathsf T})F\,dy ,
\]
respectively. The derivative here varies $\mu$ with the coefficient
$a$ held fixed. The shear $-T_E$ comes from varying the initial
energy at fixed $\lambda$ in \eqref{eq:return}. If $w_1$ is the
first component of the second column of $F$, then $\det F=1$ gives
\[
 F^{-1}(-\mathbf j\mathbf i^{\mathsf T})F
   =\begin{pmatrix}
      w_1 h' & w_1^2\\
      -(h')^2 & -h'w_1
     \end{pmatrix}.
\]
After left multiplication by $J_0$ the trace is $T_E(h')^2$.
Consequently $\Delta'(\lambda)=-T_E d^2$.
Divide \eqref{eq:product} by $1-\mu/\lambda$ and let $\mu$ increase
to $\lambda$. Summability gives
$-\lambda\Delta'(\lambda)=\lambda a_*D_*$, which proves
\eqref{eq:D} by \eqref{eq:return}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Combining \eqref{eq:mlambda} with the determinant formula
\eqref{eq:D} of Lemma~\ref{lem:det}, we find
\[
 \lambda a_*m_\lambda D_*
 = 2B^2 a_* \frac{R'}{8BB'}\frac{d^2B'}{a_* B}
 =\frac{d^2 R'(E)}4 .
\]
Thus \eqref{eq:limitJN} equals $C(p,x)/\sqrt{2\pi pq}$. This is a
continuous function of $(p,x)$. Proposition~\ref{prop:weighted} gives
the stated limit along every convergent parameter and phase sequence.
Compactness therefore makes the convergence uniform, including in
$\theta$.

The circle has mass one, so \eqref{eq:phaseaverage} now yields
\[
 e^{NI}\PP_0(Z=0,\Aev)
 =\frac{\sqrt N}{N}
   \left(\frac{C(p,x)}{\sqrt{2\pi pq}}+o(1)\right).
\]
Stirling's formula gives
$\PP_0(Z=0)=\binom Ns p^s q^t=(1+o(1))/\sqrt{2\pi Npq}$
uniformly on $\mathcal K$. Division by this probability cancels
the remaining power of $N$ and proves \eqref{eq:tail}.
\end{proof}

\section{Conditional profiles and excess size}\label{sec:consequences}

The orbit in Proposition~\ref{prop:orbit} describes the word under the
tail event. In the following statement $H$ is taken under the uniform
word law. The distance to the orbit is independent of the representative
of the cyclic class.

\begin{corollary}\label{cor:profile}
For each $\rho>0$ there is $c>0$ such that, uniformly on $\mathcal K$
for all large $N$,
\[
 \PP\left(\min_{\theta\in\T}\norm{H-h_\theta}_\infty\ge\rho
            \,\middle|\, X\ge xM\right)\le e^{-cN}.
\]
Moreover, uniformly on $\mathcal K$ and for $z$ in bounded subsets of
$[0,\infty)$,
\[
 \PP\left(N(X/M-x)\ge z\,\middle|\, X\ge xM\right)
     =\exp\{-zI_p'(x)\}+o(1).
\]
\end{corollary}

\begin{proof}
Each difference $H-h_\theta$ is $2$-Lipschitz on the circle. If its
supremum norm is at least $\rho$, its absolute value is at least
$\rho/2$ on an arc of length at least $\min(1,\rho/2)$.
The first assertion follows from \eqref{eq:localize} divided by the
joint probability estimated in the proof of Theorem~\ref{thm:main}.
For the second, take the ratio of \eqref{eq:tail} at $x+z/N$ and $x$.
Both parameter pairs stay in a common compact subset of $(0,1)^2$.
Continuity and positivity of $C$ and the uniform first-order expansion
of $I_p$ give the claim.
\end{proof}

The word law also allows us to retain the location of the excursion.
Let $\tau_\theta f(y)=f(y-\theta)$ on $\T$ and let $\widehat\theta$
minimize $\norm{H-h_\theta}$, taking the least representative in
$[0,1)$ in case of ties. The minimizer is unique with conditional
probability tending to one by Lemma~\ref{lem:phase} and
Corollary~\ref{cor:profile}. Define
\[
 \widehat Y_N=\sqrt N\bigl(\tau_{-\widehat\theta}H-h\bigr),
 \qquad S_N=N(X/M-x),
\]
where $h$ has the initial condition in \eqref{eq:ode}.

\begin{corollary}\label{cor:fluctuations}
As $N\to\infty$ with $(p,x)$ converging to a point of $(0,1)^2$,
the conditional law of $(\widehat\theta,\widehat Y_N,S_N)$ given
$X\ge xM$ converges weakly on $\T\times\HH\times[0,\infty)$ to
the product of the uniform law on $\T$, a centered Gaussian law on
$\HH$ and the exponential law of rate $I_p'(x)$. All limiting data
are evaluated at the limiting parameters and phase zero. The Gaussian
is supported on $\{e,h\}^\perp$ and has covariance
\[
 \Sigma-\frac{(\Sigma h)\otimes(\Sigma h)}{m_\lambda},
 \qquad \Sigma=(\LL-\lambda)^{-1}_{e^\perp},
\]
where $\Sigma$ is extended by zero on the span of $e$ and
$(v\otimes v)f=\ip{v}{f}v$.
\end{corollary}

\begin{proof}
In \eqref{eq:phaseaverage} we may insert a bounded continuous test
of the three variables on both sides, evaluating it on the right at
$H=h_\theta+y/\sqrt N$ and the corresponding excess. The localization
error is multiplied at most by the supremum norm of the test.
At each fixed $\theta$, the variables on the right are integrated
against $\nu_{N,\theta}$. By \eqref{eq:size} and \eqref{eq:radial},
the exact relation on $Z=0$ is
\begin{equation}\label{eq:excess}
 w+\frac{\lambda}{2}\norm{y}^2-b_N
   =\frac{\lambda}{N^3}(X-xM)
   =\frac{\lambda M}{N^4} S_N .
\end{equation}
The coefficient $\lambda M/N^4$ tends to $\lambda p^2q^2/24=I_p'(x)$.

On $\norm{y}\le L$ the minimizing phase lies in the arc of
Lemma~\ref{lem:phase} for all large $N$. Since
$F(\theta)=\ip{y}{h_\theta'}/\sqrt N$ and
$F'(\theta)=d^2+O_L(N^{-1/2})$, the uniform lower bound on $F'$
first gives $|\widehat\theta-\theta|=O_L(N^{-1/2})$ in that arc.
Expanding $F(\widehat\theta)=0$ and then $h_{\widehat\theta}$ gives
\begin{align*}
 \sqrt N(\widehat\theta-\theta)
   &=-\frac{\ip{y}{h_\theta'}}{d^2}+O_L(N^{-1/2}),\\
 \sqrt N(H-h_{\widehat\theta})
   &=(1-e_\theta\otimes e_\theta)y+O_L(N^{-1/2})
       \quad\text{in }\HH .
\end{align*}
Translation is jointly continuous on $\T\times\HH$ by density of
continuous functions and the isometry of each translation. Hence for
every convergent sequence of inputs $(w,y)$ in the supports, the
aligned fluctuation tends to
$\tau_{-\theta}(1-e_\theta\otimes e_\theta)y$ at the limiting input.
Together with \eqref{eq:excess} this permits the continuous mapping
theorem in Proposition~\ref{prop:weighted}.

In \eqref{eq:weightedmeasure} change variables to
$v=w+\lambda\norm{y}^2/2$. The measure factors into
$\ind_{\{v\ge0\}}e^{-v}\,dv$ and the weighted Gaussian measure
of \eqref{eq:weighted}. Projection off $e_\theta$ integrates out the
phase coordinate as in \eqref{eq:phasefactor}. By the conditioning
argument following \eqref{eq:orthfactor}, translation back to phase
zero leaves, after normalization, the Gaussian of covariance $\Sigma$
conditioned to be orthogonal to $h$. Its covariance is the stated
one since $\ip{h}{\Sigma h}=m_\lambda$. The scalar $v$ remains
independent and has rate one.

The masses $J_N(\theta)$ are uniformly bounded and converge to the
same positive limit at every phase. Dominated convergence in
\eqref{eq:phaseaverage}, followed by division by the joint tail
probability, therefore averages the limiting test over uniform
$\theta$, which gives the asserted product law.
\end{proof}

\subsection*{Behavior at small thresholds}

The lower endpoint illustrates the change of scale. Formula
\eqref{eq:periodint}, with opposite angles paired, gives bounded $B'$
as $E\downarrow0$ by smoothness of $U$. Since $2A'=B$, we have
$R'(0+)=1/(2B(0+)^2)=pq/(4\pi^2)$. Consequently, for fixed $p$,
\[
 I_p(x)\sim \frac{\pi^2pq}{6}x,\qquad C(p,x)\longrightarrow 2
 \qquad(x\downarrow0).
\]
These are limits of the two functions in \eqref{eq:answer}.
The uniform estimate in Theorem~\ref{thm:main} concerns interior
thresholds. Extending it to shrinking thresholds with $Nx\to\infty$
would require control of the phase and the spectral gap as the orbit
contracts to zero.

\bibliographystyle{plain}
\bibliography{refs}

@article{Anderson,
  author = {Anderson, Jaclyn},
  title = {Partitions which are simultaneously $t_1$- and $t_2$-core},
  journal = {Discrete Mathematics},
  volume = {248},
  number = {1--3},
  pages = {237--243},
  year = {2002},
  doi = {10.1016/S0012-365X(01)00343-0}
}

@article{EvenZohar,
  author = {Even-Zohar, Chaim},
  title = {Sizes of simultaneous core partitions},
  journal = {Journal of Combinatorial Theory, Series~A},
  volume = {185},
  pages = {105536},
  year = {2022},
  doi = {10.1016/j.jcta.2021.105536}
}

@article{KirstenMcKane,
  author = {Kirsten, Klaus and McKane, Alan J.},
  title = {Functional determinants for general {Sturm--Liouville} problems},
  journal = {Journal of Physics~A: Mathematical and General},
  volume = {37},
  number = {16},
  pages = {4649--4670},
  year = {2004},
  doi = {10.1088/0305-4470/37/16/014}
}

@article{Nikitin,
  author = {Nikitin, Ya. Yu.},
  title = {Large deviations and asymptotic efficiency of a statistic of integral type.~{II}},
  journal = {Journal of Soviet Mathematics},
  volume = {24},
  number = {5},
  pages = {585--603},
  year = {1984},
  doi = {10.1007/BF01702336}
}

@article{OlssonStanton,
  author = {Olsson, J{\o}rn B. and Stanton, Dennis},
  title = {Block inclusions and cores of partitions},
  journal = {Aequationes mathematicae},
  volume = {74},
  pages = {90--110},
  year = {2007},
  doi = {10.1007/s00010-006-2867-1}
}

@article{Schaaf,
  author = {Schaaf, Renate},
  title = {A class of {Hamiltonian} systems with increasing periods},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume = {363},
  pages = {96--109},
  year = {1985},
  doi = {10.1515/crll.1985.363.96}
}
\end{document}